\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{aliascnt}

\usepackage{booktabs,tabularx,array,longtable}
\usepackage{float}
\usepackage{graphicx}
\usepackage{tikz}
\usepackage{enumitem}

\usepackage{natbib}
\usepackage{xurl}
\usepackage[
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=blue!55!black,
  urlcolor=blue!55!black
]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\usepackage{algorithm}
\usepackage{algpseudocode}

\hypersetup{
  pdftitle={Capacity of the bands of line counts of point sets with a long line},
  pdfauthor={Mark Kim}
}

\crefname{theorem}{theorem}{theorems}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{definition}{definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{remark}{remark}{remarks}
\Crefname{remark}{Remark}{Remarks}
\crefname{example}{example}{examples}
\Crefname{example}{Example}{Examples}
\crefname{section}{section}{sections}
\Crefname{section}{Section}{Sections}
\crefname{subsection}{section}{sections}
\Crefname{subsection}{Section}{Sections}
\crefname{figure}{figure}{figures}
\Crefname{figure}{Figure}{Figures}
\crefname{table}{table}{tables}
\Crefname{table}{Table}{Tables}
\crefname{appendix}{appendix}{appendices}
\Crefname{appendix}{Appendix}{Appendices}

\newtheorem{theorem}{Theorem}[section]

\newaliascnt{proposition}{theorem}

\aliascntresetthe{proposition}

\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}

\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}

\theoremstyle{definition}

\newaliascnt{definition}{theorem}

\aliascntresetthe{definition}

\newaliascnt{remark}{theorem}

\aliascntresetthe{remark}

\newaliascnt{example}{theorem}

\aliascntresetthe{example}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\code}[1]{\texttt{\detokenize{#1}}}

\title{Capacity of the bands of line counts of point sets with a long line}
\author{Mark Kim\\Independent Researcher\\\texttt{m7db@mail.ru}}
\date{December 6, 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $S$ be a set of $n=m+j$ real points with exactly $m$ on a line $\ell$ and $j\ge3$ off $\ell$. Kelly and Moser proved $L(S)\ge1+jm-\binom j2$, and Salamon and Erdős showed that all values of $L(S)$ in the band $1+jm+\{\delta:|\delta|\le\binom j2\}$, except $1+jm+\binom j2-1$ and $1+jm+\binom j2-3$, occur once $m\ge\binom j2$. We prove that the same holds as soon as $m\ge2j-3$, and that the lowest value of the band occurs if and only if $m\ge j$. For $j\le5$ the exact threshold is $m\ge j$, and for $j=6$ it is $6$ or $7$. The constructions use regular polygons and directions at infinity; the small cases use an exhaustive search over lattice sets.

\medskip\noindent\textbf{Keywords:} lines determined by points, collinear points, spectrum of line counts, regular polygon, directions.

\noindent\textbf{MSC 2020:} 52C10, 52C30.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $S$ be a finite set of points in the real projective plane, and let
$L(S)$ denote the number of lines containing at least two points of $S$.
We consider sets with a distinguished line $\ell$ containing exactly $m$
points, while the remaining $j\ge3$ points lie off $\ell$.

Kelly and Moser \citep{km} established the lower bound
$L(S)\ge1+jm-\binom j2$. Salamon and Erd\H{o}s \citep{se} determined
the possible deviations from the central term and proved that every
admissible value is attained when $m\ge\binom j2$. The purpose of this
paper is to reduce the required number of points on the distinguished
line and to determine when the lowest value in the band is attainable.

The principal construction uses regular polygons and the interpretation
of points on $\ell$ as directions after a projective transformation.
It yields the bound $m\ge2j-3$ for the full band. We also prove that
the lowest value occurs precisely when $m\ge j$. For $j\le5$, the
threshold for the full band is exactly $j$. For $j=6$, the present
results place it at either $6$ or $7$.

\subsection*{Main results}

The complete statements are given in Section~\ref{sec:main}. The first
result improves the earlier sufficient condition
$m\ge\binom j2$ to a linear condition in $j$. The second gives an
exact threshold for the lowest value, and the third records the exact
small-$j$ conclusions established by the constructions and computation.

\subsection*{Organisation}

Section~\ref{sec:prelim} introduces the notation and proves the
counting identity. Section~\ref{sec:main} states the main results.
Section~\ref{sec:proofs} proves the general realization theorem and
the characterization of the lowest value. Section~\ref{sec:algorithm}
describes the finite search used for the small cases, and
Section~\ref{sec:verification} records the computational checks.
The discussion and conclusion appear in
Sections~\ref{sec:discussion} and~\ref{sec:conclusion}.

\section{Definitions and preliminaries}\label{sec:prelim}

Let $\ell$ be a line with $|S\cap\ell|=m$, and put
$M=S\cap\ell$, $X=S\setminus\ell$, and $|X|=j$.
A \emph{block} is a line containing at least two points of $X$.
A block is \emph{hit} if it meets $\ell$ at a point of $M$, and
\emph{free} otherwise. For a block $\lambda$, write
$k_\lambda=|\lambda\cap X|$.

Define
\[
\Delta_j=
\Bigl\{\delta\in\Z:\ |\delta|\le\binom j2\Bigr\}
\setminus
\Bigl\{\binom j2-1,\ \binom j2-3\Bigr\}.
\]

\begin{lemma}\label{l:count}
\[
L(S)=1+jm+
\sum_{\lambda\text{ free}}1-
\sum_{\lambda\text{ hit}}(k_\lambda-1),
\qquad
\sum_\lambda\binom{k_\lambda}2=\binom j2.
\]
Consequently,
\[
L(S)-1-jm=\binom j2-T,
\]
where $T=\sum_\lambda\tau(\lambda)$, with
\[
\tau(\lambda)=
\begin{cases}
\binom{k_\lambda}2-1,&\lambda\text{ free},\\
\binom{k_\lambda}2-1+k_\lambda,&\lambda\text{ hit}.
\end{cases}
\]
Moreover, $T$ is a sum of numbers from
$\{0,2\}\cup\{5,6,\dots\}$ and
$0\le T\le2\binom j2$.
\end{lemma}

\begin{proof}
Each pair of $X$ lies on exactly one block. A line other than $\ell$
contains at most one point of $M$; the lines other than $\ell$ are the
blocks and the lines through exactly one point of $X$. A pair
$(Q,P)\in M\times X$ lies on a block if and only if it lies in a hit
block through $Q$; a hit block absorbs exactly $k_\lambda$ such pairs.
Hence $jm-\sum_{\mathrm{hit}}k_\lambda$ lines contain exactly one
point of $X$, and adding $\ell$ and the blocks gives the formula.

For the second part, $0\le\tau\le2\binom{k_\lambda}2$ since
$k_\lambda-1\le\binom{k_\lambda}2$, and
$\tau\in\{0,2\}$ for $k_\lambda=2$,
$\tau\in\{2,5\}$ for $k_\lambda=3$, while
$\tau\ge5$ for $k_\lambda\ge4$. Thus $T\notin\{1,3\}$ and
$\delta=\binom j2-T\in\Delta_j$.
\end{proof}

Every $T$ that is even, or odd and at least $5$, in
$[0,2\binom j2]$ corresponds to exactly one $\delta\in\Delta_j$.
The realization argument below constructs every such $T$.

\section{Main results}\label{sec:main}

\begin{theorem}\label{t:all}
Let $j\ge3$. If $m\ge2j-3$, then
\[
\{L(S)-1-jm\}=\Delta_j
\]
over all real sets $S$ of $m+j$ points with exactly $m$ points
on a line.
\end{theorem}

\begin{theorem}\label{t:bottom}
Let $j\ge3$. The value
\[
L(S)=1+jm-\binom j2
\]
occurs for real sets if and only if $m\ge j$. Hence the threshold
in Theorem~\ref{t:all} lies between $j$ and $2j-3$; it equals $3$
for $j=3$.
\end{theorem}

\begin{theorem}\label{t:small}
For $j\in\{3,4,5\}$ the set of line counts of $(m+j)$-point sets
with exactly $m$ points on a line equals $1+jm+\Delta_j$ if and only
if $m\ge j$. For $j=6$ it equals $1+6m+\Delta_6$ for every $m\ge7$
and differs from it for $m\le5$.
\end{theorem}

\begin{corollary}\label{cor:fixed-n}
For $n$ points all values of the band with $j$ outside points occur
whenever $3j\le n+3$. For $n=27$ this covers $j\le10$, whereas
$m\ge\binom j2$ covers only $j\le6$. For $j\le5$ it suffices that
$n\ge2j$.
\end{corollary}

\section{Proofs and auxiliary arguments}\label{sec:proofs}

\subsection{Proof of Theorem~\ref{t:all}}\label{subsec:proof-all}

Apply a projective transformation so that $\ell$ is the line at
infinity; then $X$ is an affine set and the points of $M$ are
directions. A block is hit if and only if its direction lies in $M$.
Let $P_k$ be a regular $k$-gon: no three vertices are collinear,
and its chords have exactly $k$ directions for $k\ge3$, and one
direction for $k=2$.

We use generic choices in the following precise sense. Each unwanted
collinearity or coincidence of two directions is described by a
proper algebraic condition on the coordinates of the points being
chosen. There are only finitely many such conditions, so they can be
avoided simultaneously. In the odd construction, the point $R$ is
chosen first on $VV'$ outside the finite set of exceptional positions
that create an additional collinear triple or a coincidence of
directions; the points of $G$ are then chosen generically.

\paragraph{Even $T=2h$, $0\le h\le\binom j2$.}
If $h=0$, take $X$ to be a generic set of $j$ affine
points with no three collinear. Choose $M$ to consist of $m$ distinct points of $\ell$
avoiding the finitely many directions determined by pairs
of points of $X$. Then every block is free, and $T=0$.

For $h\ge1$, let $j_0$ be maximal with
$\binom{j_0}2\le h$ and 
$r=h-\binom{j_0}2$, so $0\le r\le j_0-1$; if $j_0=j$ then $r=0$.
Take $X=P_{j_0}\cup G$ with $G$ generic and $|G|=j-j_0$.
All blocks are $2$-blocks. If $j_0<j$, fix a point $Q\in G$
and choose $r$ distinct vertices $W_1,\dots,W_r$ of $P_{j_0}$;
use the chords $QW_i$. By the generic choice, these chords have
pairwise distinct directions, none among the polygon directions.
If $j_0=j$, then $r=0$. Let $D$ consist of the directions of
$P_{j_0}$ and of these $r$ chords. Put $M=D$ together with
$m-|D|$ generic points of $\ell$. The hit blocks are the
$\binom{j_0}2$ polygon chords and the $r$ chosen chords, so $T=2h$. Here
$|D|\le j_0+r\le2j_0-1\le2j-3$ if $j_0\le j-1$, and
$|D|=j\le2j-3$ if $j_0=j$, $j\ge3$.

\paragraph{Odd $T=5+2h'$, $0\le h'\le\binom j2-3$.}
Let $j_0\ge2$ be maximal with $\binom{j_0}2\le h'+1$ and
$r=h'+1-\binom{j_0}2$; then $j_0\le j-1$. Take
$X=P_{j_0}\cup\{R\}\cup G$, where $R$ lies on the line
through two vertices $V,V'$ of $P_{j_0}$ (for $j_0=2$ these are
the two points), and $G$ is generic with
$|G|=j-j_0-1$. Choose $R$ as described above, so that
$\{V,V',R\}$ is the only collinear triple. If $j_0\le j-2$,
fix $Q\in G$ and choose $r$ distinct vertices $W_i$ of
$P_{j_0}$; use the chords $QW_i$. If $j_0=j-1$, then
$G=\varnothing$ and $r\le j_0-2$; choose $r$ distinct vertices
$W_i$ of $P_{j_0}$ other than $V,V'$ and use the chords $RW_i$.
The generic choices ensure that these selected chords have distinct
directions, different from the polygon directions and from the
direction of the triple. Let $D$ consist of the directions of
$P_{j_0}$ and of these $r$ chords, and let $M$ be $D$ plus
generic points of $\ell$. The triple is hit, since its direction is
that of $VV'$; the $2$-blocks hit are the $\binom{j_0}2-1$ other
polygon chords and the $r$ chosen ones. Hence
\[
T=5+2\left(\binom{j_0}2-1+r\right)=5+2h',
\]
and $|D|\le j_0+r\le2j_0-1\le2j-3$.
This completes the proof of Theorem~\ref{t:all}.

\subsection{Proof of Theorem~\ref{t:bottom}}\label{subsec:proof-bottom}

The equality $L(S)=1+jm-\binom j2$ holds if and only if
$T=2\binom j2$, which holds if and only if every block is a hit
$2$-block. The pairs hit at a point $Q\in M$ are disjoint, so the
edges of $K_j$ split into at most $m$ matchings and
$m\ge\chi'(K_j)\ge j-1$, with $\chi'(K_j)=j$ for odd $j$.
If $j$ is even and $m=j-1$, the number of lines through exactly
two points of $S$ is $jm-2\binom j2=0$ by Lemma~\ref{l:count},
contradicting the Sylvester--Gallai theorem. Thus $m\ge j$.

Conversely, for $m\ge j$, Theorem~\ref{t:all}'s construction with
$h=\binom j2$ gives $X=P_j$ with $|D|=j\le m$.

\section{Algorithm or computational method}\label{sec:algorithm}

\subsection{Finite search for small $j$}

Let $c_j(T)$ be the least number of points of $M$ needed to realize
$T$. The proof of Theorem~\ref{t:all} shows $c_j(T)\le2j-3$.
For $j=4,5,6$, an exhaustive search over all $j$-subsets of an
integer grid ($6\times6$ for $j=4,5$, and $5\times5$ for $j=6$)
with at most one collinear triple, followed by a subset-sum search
over the direction classes (for odd $T$ the class of the triple is
forced), gives upper bounds for $c_j$.

Write $h=T/2$ for even $T$ and $h'=(T-5)/2$ for odd $T$.
The best costs found are shown in Table~\ref{tab:costs}.

\begin{table}[ht]
\centering
\small
\caption{Computed upper bounds for the number of directions needed.}
\label{tab:costs}
\begin{tabular}{@{}lll@{}}
\toprule
$j$&even $T$, $h=0,\dots,\binom j2$&odd $T$, $h'=0,\dots,\binom j2-3$\\
\midrule
4&0,1,1,2,2,3,4&1,2,3,4\\
5&0,1,1,2,2,3,3,4,4,5,\textbf{5}$^*$&1,1,2,2,3,3,4,5\\
6&0,1,1,1,2,2,2,3,3,3,4,4,5,5,\textbf{7},6&1,1,2,2,2,3,3,3,4,5,5,6,\textbf{7}\\
\bottomrule
\end{tabular}
\end{table}

${}^*$ The regular pentagon realizes $h=10$ with $5$ directions;
the grid contains no regular pentagon. Thus every cost is at most
$j$ for $j=4,5$, which with Theorem~\ref{t:bottom} proves
Theorem~\ref{t:small} for $j\le5$. For $j=6$ every cost is at most
$7$ and the two entries equal to $7$ occur at the top of the band
($T=28$ and $T=29$); this gives $m\ge7$ in Theorem~\ref{t:small}
and shows that the true threshold for $j=6$ is $6$ or $7$.
The script \code{band_thresholds.py} reproduces the table.

\paragraph{Remark.}
Annealing over integer sets of six points without three collinear
(script \code{band_direction_search.py}) finds sets with $6$
directions (the affine regular hexagon) and then none with $7$;
the next direction counts found are $8$ and $9$. A realization of
$T=28$ with six points of $M$ would need a $6$-point set with
$7$ directions, exactly one of whose chords lies alone in its
direction. No such set was found, so the threshold for $j=6$ is
probably $7$, and the equality of the threshold with $j$ does not
extend to $j=6$ on present evidence.

\section{Verification and computational results}\label{sec:verification}

For $j=3,\dots,9$, $m=2j-3$ and every admissible $T$, the
construction was built numerically and the number of lines counted.
In all cases
$L(S)=1+jm+\binom j2-T$, and the largest number of directions
used is $2j-3$. Table~\ref{tab:verification} records the maximum direction
count and the number of admissible $T$ values tested.

\begin{table}[ht]
\centering
\caption{Numerical checks of the constructions.}
\label{tab:verification}
\begin{tabular}{@{}lccccccc@{}}
\toprule
$j$&3&4&5&6&7&8&9\\
\midrule
\# admissible $T$ tested&5&11&19&29&41&55&71\\
max $|D|$&3&5&7&9&11&13&15\\
\bottomrule
\end{tabular}
\end{table}

\section{Discussion}\label{sec:discussion}

The construction proves that the full band is attained with
$m\ge2j-3$, improving the previous sufficient condition
$m\ge\binom j2$. The lowest value has the sharper exact condition
$m\ge j$. The small cases show that the full-band threshold is $j$
for $j\le5$.

For $j=6$, the finite search gives an upper bound of $7$, while the
lowest-value theorem gives a lower bound of $6$. The computational
annealing search did not find the direction configuration required
to attain the full band with $m=6$. This is evidence, but not a
proof, that the threshold is $7$; the exact threshold for $j=6$
remains unresolved in this paper.

\section{Conclusion}\label{sec:conclusion}

We determined a linear sufficient condition, $m\ge2j-3$, for the
attainment of every admissible line-count value in the band, and
proved that the lowest value occurs exactly when $m\ge j$.
For $j\le5$ the full-band threshold is exactly $j$. For $j=6$,
the present results leave only the alternatives $6$ and $7$.

\paragraph{Data and code availability.}

The code accompanying this work is available at
\url{https://github.com/marik-11/band_capacity}.


\end{document}